\documentclass{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks,pdftitle={A Subpolynomial Bound for the Log-Rank Problem},pdfauthor={Jason Luo}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\Dcc}{\mathsf D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\ot}{\otimes}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\bil}[2]{\langle #1,#2\rangle_{\mathrm{bil}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\HS}{\mathrm F}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\vecop}{vec}

\title{A Subpolynomial Bound for the Log-Rank Problem}
\author{Jason Luo\\MIT\\\texttt{luojason@mit.edu}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We show that every total Boolean function whose communication matrix has real rank
$r\ge 1$ admits a deterministic protocol using
\[
  \exp\bigl(O(\sqrt{\log r\,\log\log r})\bigr)\text{ bits}.
\]
\end{abstract}

\section{Introduction}
Alice knows a row $x$ and Bob knows a column $y$ of a public sign matrix $F$.
How many bits must they exchange to determine $F_{xy}$? Write $\Dcc(F)$ for the
minimum worst-case cost of a deterministic protocol. A protocol of cost $b$
partitions the matrix into at most $2^b$ monochromatic rectangles. Each has
rank at most one, so $\log_2\rank F\le b$ \cite{MS}. The log-rank conjecture
of Lov\'asz and Saks \cite{LS} asks whether a polynomial in this lower bound
always suffices.

Under $\mu\times\nu$, a rectangle $A\times B$ has \emph{cost}
$-\log(\mu(A)\nu(B))$. Logs are natural unless a base is specified.
In the upper bound $H_C$ we take each logarithm to be at least one.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that for every finite sign matrix $F$
of real rank $r\ge1$,
\[
             \Dcc(F)\le H_C(r):=\exp\!\left(C\sqrt{\log r\,\log\log r}\right).
\]
Under every product distribution, $F$ has a monochromatic rectangle of cost at most $H_C(r)$.
\end{theorem}

In particular, for every fixed $\varepsilon>0$, the communication cost is
$o(r^\varepsilon)$. The theorem applies to $0/1$ matrices as well, since changing
the output alphabet changes rank by at most one. The rank throughout is the
ordinary real rank of the given matrix. We make no efficiency claim for finding
the protocol.

\paragraph{Prior work.}
Lovett \cite{Lov} proved an $O(\sqrt r\log r)$ upper bound via discrepancy
and large monochromatic rectangles. Sudakov and Tomon \cite{ST} obtained
$O(\sqrt r)$. Cogentic \cite{Cog} reported a bound of $O(r^{1/2-5\cdot10^{-6}})$
by optimizing over product distributions. Song and Zhang \cite{SZ} obtained
$O(r^{1/3}\log^7 r)$ via recursive prediction and Gaussian transport.
On the lower-bound side, Pabbaraju \cite{Pab} constructed examples requiring
$\Omega((\log r)^2)$ bits. The question of a polylogarithmic upper bound remains open.

\begin{corollary}\label{cor:xor}
If $f:\F_2^n\to\{-1,1\}$ has Fourier sparsity $s$, then it has a parity decision
tree of depth at most $H_{C'}(s)$ for an absolute $C'$.
\end{corollary}
\begin{proof}
The characters diagonalize $(f(x+y))_{x,y}$, with eigenvalues $2^n\widehat f(\xi)$.
Its rank is $s$. Hatami, Hosseini and Lovett \cite[Theorem~I.2]{HHL} give parity decision tree depth
$O(\Dcc(F)^6)$ for the XOR matrix $F$. Apply Theorem~\ref{thm:main} and increase the constant.
\end{proof}

\subsection{What makes a subpolynomial bound possible?}
A rank factorization gives a common point $p_i$ for each row and a linear function
for each column. Even with all row points in the unit ball, the linear functions
can have large norms. Our aim is more local. For many pairs $(x,y)$, we want a
small polynomial $W$ with
\[
                  W(p_i-p_x)=F_{iy}-F_{xy}\qquad\text{for every }i .
\]
We may tailor the coefficients to the pair, but all pairs must use the same
points. This asymmetry is useful. We can discard different columns at different
anchors $x$ and later extract a single rectangle by selecting a short list of
anchors. Section~\ref{sec:reduction} gives the precise reduction.

\paragraph{The obstruction to a small polynomial.}
Shrink the spatial scale in stages and project the old polynomial onto the
span of the new evaluations. Whenever the projection loses little norm, its
direction still pairs strongly with the old coefficients. After normalization
the old polynomial takes just two values, $0$ and $-2\theta$, on the row
differences, with $|\theta|$ very small. Thus $W^2+2\theta W$ vanishes there.
The challenge is to exploit this relation without assuming anything about the
locations of the points.

For example, write $\Delta_2 W(z,w)=W(z+w)-W(z)-W(w)$ when $W(0)=0$. Then
\[
 \Delta_2(W^2)=2W(z)W(w)+2(W(z)+W(w))\Delta_2W+(\Delta_2W)^2.
\]
The first term uses disjoint arguments. The others reuse an argument. Throwing
away the latter terms would lose the identity. We keep every order at once,
encoding the parts of $W(z_1+\cdots+z_s)$ that use all $s$ arguments as
coefficients of a Gaussian polynomial $f$.

\paragraph{An evolution for the square.}
We damp a coefficient whenever a subset of its arguments detects a polynomial
vanishing on the row set. The resulting positive operator $A$ generates the
flow $\dot f=-Af$. Disjoint arguments contribute $f^2$ and reused arguments
give a correction $S$. The sign identity makes $f^2+S$ small initially in the
norm induced by $(I+A)^{-1}$. The persistent pairing forces $f^2$ to remain large
in ordinary Gaussian norm. We show that the product of these two squared norms
must decrease at a rate that precludes this behavior. A weighted derivative
inequality lets us bound the error in the product rule while retaining the
norm of the product, even when its two factors are strongly dependent.

\paragraph{Why two independent columns enter the proof.}
Some terms in the product rule test two groups of coefficients from one column.
To control them, we append coordinates to each row recording the projected
coefficients of one group. Translating a vanishing polynomial from one anchor
to another now bounds the test on \emph{independent} columns.
A difficulty is that the projections depend on the appended coordinates.
We impose the required equations simultaneously by a fixed point argument.
A separate probabilistic lemma, uniform over all contraction tests, then converts
the independent estimate into one on a repeated column. Its proof uses partial
matchings to amplify the difference between the two experiments.

\paragraph{The scale of the result.}
Write $J=\log r$. An interpolation parameter $E$ leads to a cost polynomial
in $k=\exp(J/E)$. Splitting the polynomial and controlling the evolution require
$E\log E$ to be a sufficiently small multiple of $\log k$. The probabilistic
lemma also needs $\log r$ to be small compared with $(\log k)^2$. Taking
$E$ of order $\sqrt{J/\log J}$ meets both conditions. Section~\ref{sec:limits}
gives an obstruction to extending the probabilistic lemma to arbitrary dimensions.

\section{From interpolation to communication}\label{sec:reduction}
We isolate the two statements needed for the proof. The first turns local
information into a common rectangle. The second constructs that information.
For $a>0$ use the exponential feature map
\[
 q_a(z)=\bigoplus_{j\ge0}\frac{a^{j/2}}{\sqrt{j!}}z^{\ot j},
 \qquad \ip{q_a(z)}{q_a(w)}=e^{a\ip zw}.
\]
All interpolation problems involve finitely many evaluations, so minimum norm
vectors lie in finite-dimensional spans.

\begin{lemma}[Local interpolation]\label{lem:transfer}
Let $F$ have rank $r$, with row and column laws $\mu,\nu$, and let $p_i\in\R^{n_0}$
have norms at most two. Suppose that on a set of pairs $(x,y)$ of product mass
at least $c>0$ there is a vector $w=w_{xy}$ of norm at most $M$ satisfying
\begin{equation}\label{eq:fit}
       \ip{w}{q_a(p_i-p_x)}=F_{iy}-F_{xy}\qquad\text{for every row }i,
       \qquad a\ge1 .
\end{equation}
With $\ell=\log_2(16+r^2+n_0)$, there is a monochromatic rectangle of cost
\[
            O\big((1+a)\ell^4+(1+M^2)\ell^3+\ell\log(1/c)\big).
\]
\end{lemma}

\begin{proposition}[Common row representation]\label{prop:fit}
For sufficiently large $r$, put $J=\log r$, $E=\lfloor c_*\sqrt{J/\log J}\rfloor$
and $k=\exp(J/E)$, with a sufficiently small absolute $c_*>0$. For every column
law $\nu$ there are common row points as in Lemma~\ref{lem:transfer} and
parameters $a\ge1$, $M\ge0$ and $0<c\le1$ satisfying
\[
        a,\ M,\ \log n_0,\ \log(1/c)\ \le k^{O(1)}
\]
such that at \emph{each} row $x$, a set of columns of $\nu$-mass at least $c$
admits the fits in \eqref{eq:fit}.
\end{proposition}

We prove Proposition~\ref{prop:fit} in Section~\ref{sec:construct} using the heat
estimate of Section~\ref{sec:heat} and the sampling lemma of Section~\ref{sec:sampling}.
Section~\ref{sec:transfer} proves Lemma~\ref{lem:transfer} independently.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Averaging the conclusion of Proposition~\ref{prop:fit} over $\mu$ gives the
hypothesis of Lemma~\ref{lem:transfer}. The cost is $k^{O(1)}=H_{O(1)}(r)$.
For bounded rank take a most probable row profile and its majority sign.

Apply the Nisan--Wigderson reduction \cite{NW} in the quantitative form
of \cite[Theorem~1.4]{Lov}. For real $b\ge1$ set $c(b)=H_C(b)/\log 2$.
Since $c$ is nondecreasing, the uniform product case gives a rectangle of
relative size at least $2^{-c(b)}$ for every matrix of rank at most $b$.
The resulting protocol costs
\[
 O\left(\log^2 r+\sum_{j=0}^{\lfloor\log_2 r\rfloor}
                c(r/2^j)\right)\le H_{C'}(r).
\]
\end{proof}

\section{A heat equation for polynomial products}\label{sec:heat}
This section gives the analytic contradiction independently of how the tensors
are constructed. We use deliberately separated powers to make the estimates
uniform in the dimensions. For an integer $E$ set
\begin{equation}\label{eq:scales}
\begin{gathered}
 D=20E,\quad R=D^{10^6},\quad L=R^D,\quad B=4R^E,\quad \eta=L^{-4},\\
 \zeta=D^{40},\qquad \lambda_u=L^4D^{40(2D-u)}\quad(1\le u\le2D).
\end{gathered}
\end{equation}
Thus $B\le L^{0.051}$ and $L^4\le\lambda_u\le L^5$ for large $D$.

\subsection{Tensor hypotheses}
Let $V^+=\R 1\oplus V$ be a finite-dimensional real Hilbert space and a
commutative associative algebra with unit $1$ of norm one and ideal $V$.
Multiplication has norm at most four as a linear map on the Hilbert tensor
product. Denote its restriction to $V\ot V$ by $\mu_0$.
In our application $V$ consists of positive-degree monomials with a cutoff.

For $1\le u\le2D$ let $\Phi_u:V^{\ot u}\to\cM_u\ot(V^+)^{\ot u}$ be
contractions intertwining permutations of the $u$ slots, acting trivially on
$\cM_u$. Call the $V^+$ factors \emph{external}. Require
\begin{equation}\label{eq:module}
 \Phi_u^*(m\ot w)=\Phi_u^*(m\ot 1^{\ot u})\cdot w
 \qquad (w\in(V^+)^{\ot u}),
\end{equation}
where multiplication is slotwise. For each ordered split $a+b=u$, $a,b\ge1$,
assume a factorization
\begin{equation}\label{eq:factor}
\begin{aligned}
 \Phi_u&=\cL_{a,b}\big((U_a+V_a)\ot(U_b+V_b)\big),&
 Q_{a,b}&=\cL_{a,b}(U_a\ot U_b),\\
 V_i^*V_i&\preceq \Phi_i^*\Phi_i &&(i=a,b).
\end{aligned}
\end{equation}
Here $\cL_{a,b},U_i,V_i,U_i+V_i$ are contractions. The maps on the two
blocks can differ even if $a=b$. They act only on the indicated slots.

Given symmetric $T_s\in V^{\ot s}$, $1\le s\le2D$, write
\begin{equation}\label{eq:flow}
 A_s=\sum_{\varnothing\ne I\subseteq[s]}\lambda_{|I|}\Phi_{|I|,I}^*\Phi_{|I|,I},
 \qquad Z_s(t)=e^{-tA_s}T_s,\qquad 0\le t\le1.
\end{equation}
The extra index $I$ means that all other slots are carried along by the identity.
The sum preserves symmetric tensors. For an ordered cover $I\cup I'=[s]$ by
nonempty sets, place $T_{|I|}$ and $T_{|I'|}$ on these sets and multiply on their
intersection. Write $C_s(T)$ for the sum of the resulting tensors over all such
covers. For example, $C_1(T)=\mu_0(T_1\ot T_1)$.

\begin{proposition}[Heat estimate]\label{prop:heat}
For all sufficiently large $D$, the following four conditions are incompatible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\norm{T_s}\le B$ for all $s$, and $\norm{T_s}\le BR^{-9s/10}$ for $D<s\le2D$.
\item Some $v\in V$ satisfies $\norm v\le1$, $\ip v{T_1}=1$ and $\norm{\Phi_1v}\le3\eta$.
\item For some $|\theta|\le L^{-10}$ and $m_s\in\cM_s$ with $\norm{m_s}\le B^2+2|\theta|B$,
\[
                 C_s(T)+2\theta T_s=\Phi_s^*(m_s\ot 1^{\ot s})\qquad(1\le s\le2D).
\]
\item For $1\le a\le s\le D$, $1\le b\le l\le D$, and every $t\in[0,1]$,
\[
                  \norm{Q_{a,b}(Z_s(t)\ot Z_l(t))}\le L^{-10}.
\]
The test uses $a$ slots of the first tensor and $b$ of the second. The norm
includes all unused indices.
\end{enumerate}
\end{proposition}

\subsection{A weighted derivative inequality}
Complexify the spaces. Write $g$ for a standard circular complex Gaussian on $V$,
normalized by $\E|g_i|^2=1$. We evaluate holomorphic polynomials using
the bilinear contraction $\bil{T}{S}=\sum_I T_I S_I$ in a real orthonormal
basis. We use $\ip{\cdot}{\cdot}$ for Hermitian inner products, including
the Gaussian $L^2$ inner product. Subscripts on norms denote Gaussian $L^p$ norms here.
Denote the full ordered derivative by $\nabla^h$ and the falling factorial by
$(d)_h=d(d-1)\cdots(d-h+1)$, taken as zero for $h>d$.

\begin{lemma}\label{lem:deriv}
For Hilbert-valued holomorphic polynomials $p,q$ of degrees at most $d,e$,
\[
 \norm{\nabla^h p\ot\nabla^j q}_2
       \le\sqrt{(d)_h(e)_j}\,\norm{p\ot q}_2 .
\]
Both factors are evaluated at the same Gaussian point.
\end{lemma}
\begin{proof}
For a scalar polynomial $p$, multiplication $M_p$ has adjoint
$\bar p(\partial)$ on polynomials, since $\ip{g^\alpha}{g^\beta}=
\mathbf1_{\alpha=\beta}\alpha!$. The bar conjugates the coefficients.
The product rule gives
\[
 M_p^*M_p=\sum_\alpha\frac{1}{\alpha!}
                   M_{\partial^\alpha p}M_{\partial^\alpha p}^* .
\]
Indeed the terms with $\alpha$ derivatives hitting the multiplier $p$
have the remaining differential operator
$\overline{\partial^\alpha p}(\partial)/\alpha!$.
Consequently $\norm{pq}_2^2=\sum_\alpha w_\alpha$ with
$w_\alpha=\norm{M_{\partial^\alpha p}^*q}_2^2/\alpha!\ge0$.
Apply this expansion to each ordered derivative of $p$ of order $h$.
The weight $w_\alpha$ occurs with multiplicity
$\sum_{\beta\le\alpha,\,|\beta|=h}(h!/\beta!)\alpha!/(\alpha-\beta)!
=(|\alpha|)_h$. This proves the estimate when $j=0$. Sum over component
pairs and apply the estimate a second time to $q$.
\end{proof}

A symmetric coefficient $T$ of order $s$ gives a polynomial
$\bil{T}{g^{\ot s}}$ of squared norm $s!\norm T^2$. Distinct orders are
orthogonal. In particular inserting $h$ Gaussian factors by contraction costs
at most $(2D)^{h/2}$ in norm for output degrees through $2D$, by symmetrizing
and using $(j+h)!/j!\le(2D)^h$.

\subsection{The ordinary square}
\begin{proof}[Proof of Proposition~\ref{prop:heat}]
Assume (i)--(iv). On polynomials through degree $2D$ put
\[
 \cB_u=\sqrt{\lambda_u/u!}\,\Phi_u\nabla^u,\qquad
 \cB=(\cB_u)_{u=1}^{2D},\qquad A=\cB^*\cB .
\]
The output of component $u$ has degree at most $2D-u$. Its adjoint there is
\begin{equation}\label{eq:adj}
        \cB_u^*W=\sqrt{\lambda_u/u!}\,\bil{g^{\ot u}}{\Phi_u^*W(g)} .
\end{equation}
On order $s$ the operator $A$ acts as $A_s$. Differentiation contributes
$(s)_u$, and reinsertion symmetrizes over $\binom su$ subsets. Division by $u!$
leaves exactly their sum. Define
\[
 f=f(t,g)=\sum_{s=1}^D\frac{\zeta^{s/2}}{s!}\bil{Z_s(t)}{g^{\ot s}},
 \qquad X=f^2,\qquad W=f\cB f.
\]
Then $\dot f=-Af$. The product rule and \eqref{eq:adj}, which commutes with
scalar multiplication in the indicated degree range, give
\begin{equation}\label{eq:square}
       \cB X=2W+C,\qquad \dot X=-AX+\cB^*C .
\end{equation}
We show that
\begin{equation}\label{eq:error}
        \norm C_2\le o(1)\norm W_2+L^{-4},\qquad
        \norm W_2\le\norm{\cB X}_2+L^{-4}.
\end{equation}
Indeed $C_u$ sums the terms
$\sqrt{\lambda_u/u!}\,\Phi_u(\nabla^a f\ot\nabla^b f)$ over all placements
of positive orders $a+b=u$. Since $\Phi_u$ intertwines slot permutations,
each of the $\binom{u}{b}$ placements has the same norm as the one with
the first $a$ slots together. For this placement, first retain $Q_{a,b}$
in \eqref{eq:factor}.
For orders $s,l$ of $f$, the remaining Gaussian insertion acts on the tensor
in (iv) times $\zeta^{(s+l)/2}/((s-a)!(l-b)!)$. Thus all retained terms together
cost at most
\[
        (2D)^4 2^{2D}\sqrt{\lambda_1}\,\zeta^D\sqrt{(2D)!}\,L^{-10}
        \le L^{-4}.
\]
The difference uses $V_a\ot(U_b+V_b)$ and $U_a\ot V_b$ followed by $\cL_{a,b}$.
For the first, use $V_a^*V_a\preceq\Phi_a^*\Phi_a$ and keep the whole
$\Phi_a\nabla^a f$ as the multiplier in Lemma~\ref{lem:deriv}. Including
placements the norm is bounded by
\[
 \binom{a+b}{b}\sqrt{\frac{\lambda_{a+b}a!}{\lambda_a(a+b)!}}
       \sqrt{(D)_b}\,\norm{f\cB_a f}_2
 \le (2D^{-18})^b\norm W_2 .
\]
Interchange $a,b$ for the second term. Summing over at most $(2D)^2$ pairs
gives the first estimate of \eqref{eq:error}, and $2W=\cB X-C$ gives the second.

\paragraph{The correction for shared arguments.}
Set
\[
 S=\sum_{h=1}^D\frac{\zeta^{-h/2}}{h!}
 \bil{g^{\ot h}}{\mu_0^{\ot h}(\nabla^h f\ot\nabla^h f)},\qquad P=X+S ,
\]
pairing corresponding derivative indices. Lemma~\ref{lem:deriv} and Gaussian
insertion imply
\[
 \norm S_2\le \sum_{h\ge1}
 \frac{(4\sqrt{2D}\,D/\sqrt\zeta)^h}{h!}\norm X_2=o(1)\norm X_2 .
\]
The essential additional fact is
\begin{equation}\label{eq:shared}
                    \dot S=\cB^*N,\qquad \norm N_2=o(1)\norm W_2 .
\end{equation}
To see it, differentiate one input in time and double. Write
$-\dot f=\sum_u\cB_u^*G_u$ where $G_u=\cB_u f$. In $\nabla^h\cB_u^*G_u$ let $j$ derivatives hit
explicit Gaussian factors in \eqref{eq:adj}. There are $\binom hj(u)_j$
assignments. The $j$ newly exposed slots of $\Phi_u^*$ are multiplied by
the corresponding indices of $\nabla^h f$. By \eqref{eq:module}, perform
these multiplications on the external indices of $G_u$ instead.
The matching $j$ factors of $g$ from the definition of $S$ restore the
$u$-fold insertion. The other $h-j$ multiplications pair derivatives of
$G_u$ and $f$ and use the remaining $h-j$ Gaussian factors.

Thus each assignment, before its scalar from $S$, equals $\cB_u^*K_0$
where $K_0$ has degree at most
$(D-u-h+j)+(D-h)+(h-j)=2D-u-h$. On pure tensors this is the slotwise
description above, and linearity gives the identity on the full tensor space.
In particular no adjoint truncation occurs. We have
\[
 \norm{K_0}_2\le 4^h(2D)^{(h-j)/2}
       \norm{\nabla^{h-j}G_u\ot\nabla^h f}_2
 \le 4^h(2D)^{h/2}D^h\norm{G_u f}_2.
\]
The total number of assignments is at most $(1+u)^h$. The resulting coefficient
of $\norm{G_u f}_2$ is bounded by
$2\sum_{h\ge1}(4(1+2D)\sqrt{2D}\,D/\sqrt\zeta)^h/h!=o(1)$.
Summing squared bounds in $u$ proves \eqref{eq:shared}.

\paragraph{Two initial norms and a persistent lower bound.}
Let $K=(I+A)^{-1}$. We claim
\begin{equation}\label{eq:initial}
 \norm{X(0)}_2\le L^{0.12},\qquad
 \norm{K^{1/2}P(0)}_2\le L^{-0.7},\qquad
 \norm{X(t)}_2\ge\zeta/4\quad(0\le t\le1).
\end{equation}
In the convention $\zeta^{s/2}/s!$, the order $s$ coefficient of $P(0)$
is $C_s(T)$ restricted to input orders at most $D$. Indeed two input sets
of sizes $a,b$ with intersection $h$ give denominator
$(a-h)!(b-h)!h!$, hence exactly $s!/((a-h)!(b-h)!h!)$ ordered covers
after symmetrization. The terms with $h=0$ alone give $X(0)$, of norm at
most $2D\,3^{2D}\zeta^D B^2\le L^{0.12}$.

By (i), the omitted covers through order $2D$ have total norm at most
$2D\,3^{2D}4^{2D}\zeta^DB^2R^{-9D/10}\le L^{-0.75}$.
The linear correction $2\theta T_s$ costs at most $4D\zeta^DB|\theta|$.
Both estimates hold after applying $K^{1/2}$. By (iii) the corrected
coefficient $\Phi_s^*(m_s\ot 1^{\ot s})$ is symmetric, so $K^{1/2}$
acts on it as $(I+A_s)^{-1/2}$. The full subset in \eqref{eq:flow} gives
$A_s\succeq\lambda_s\Phi_s^*\Phi_s$, hence
$\norm{(I+A_s)^{-1/2}\Phi_s^*}\le\lambda_s^{-1/2}$. The total contribution
is at most $2D\zeta^DL^{-2}(B^2+2|\theta|B)$. This proves the second bound.
Finally $(1-e^{-x})^2\le x$ for $x\ge0$ and (ii) yield
\[
 |\ip v{Z_1(t)}|\ge1-B\norm{(I-e^{-tA_1})v}
       \ge1-3B\sqrt{\lambda_1}\eta\ge1/2 .
\]
Orthogonality gives $\norm{X(t)}_2=\norm f_4^2\ge\norm f_2^2\ge\zeta/4$.

\paragraph{Multiplying the energies.}
Put $x=\norm X_2^2$, $y=\norm{\cB X}_2^2$, $z=\norm{K^{1/2}P}_2^2$.
By \eqref{eq:square}--\eqref{eq:shared} and \eqref{eq:initial}, for large $D$
we have, with $d=1/8$,
\[
 \dot P=-AX+\cB^*(C+N),\quad
 \norm C_2+\norm{C+N}_2\le d(\sqrt y+\sqrt x),\quad
 \operatorname{Re}\ip PX\ge(1-d)x .
\]
Since $KA=I-K$ and $\norm{KP}_2,\norm{\cB KP}_2\le\sqrt z$, differentiation gives
\[
 \dot x\le-y+2d^2x,\qquad
 \dot z\le-2(1-d)x+2(1+d)\sqrt{zx}+2d\sqrt{zy}.
\]
In $(xz)'/x$, bound $2d\sqrt{zy}-zy/x$ by $d^2x$ and
$2(1+d)\sqrt{zx}$ by $x/4+4(1+d)^2z$. It follows that
$(xz)'\le-x^2+6xz$. Hence
\[
           \int_0^1 e^{-6t}x(t)^2\dd t\le x(0)z(0)\le L^{0.24-1.4}.
\]
The last inequality of \eqref{eq:initial} contradicts this as $D$ grows.
\end{proof}

\section{Constructing a common row representation}\label{sec:construct}
We now prove Proposition~\ref{prop:fit}. We will use the following sampling
lemma, proved in Section~\ref{sec:sampling}. A restriction of cost $b$
means conditioning on an event of probability $e^{-b}$.

\begin{lemma}[Two samples]\label{lem:sample}
Let $(u_i)$ be a finite probability list in a real Hilbert unit ball with
span dimension $d_0$. Put $N=2+2d_0$. If $k$ is sufficiently large and
$\log N\le10^{-8}(\log k)^2$, there is a restriction of cost $O(k\log N)$
on which every linear contraction $Q$ from the tensor square into any real
Hilbert space satisfies
\[
   \E_{i,j}\norm{Q(u_i\ot u_j)}^2\le k^{-1}
    \quad\Longrightarrow\quad
   \E_i\norm{Q(u_i\ot u_i)}^2\le k^{-1/1024}.
\]
The two indices on the left are independent under the restricted law.
The same restriction works for every $Q$.
\end{lemma}

\subsection{Scaling and projection}
Use $J,E,k$ from Proposition~\ref{prop:fit} and the parameters of
\eqref{eq:scales}. Choose $c_*$ so small that $k\ge L^{10^8}$ for all large
$r$. This is possible because $\log L/\log k=20\cdot10^6 E^2\log D/J$.
Also $J=L^{o(1)}$. Put
\begin{equation}\label{eq:stages}
\begin{gathered}
 m=\left\lfloor\frac{J-2\log k}{E\log R}\right\rfloor,\quad
 T=R^m,\quad t_j=T/R^j,\quad h=k^2T^2,\\
 \gamma=kT^E/r,\qquad G_j=D^{10j}\lceil J^2\rceil\qquad (0\le j\le m).
\end{gathered}
\end{equation}
Then $m\to\infty$, $T\le k$, $k^{-1}R^{-E}\le\gamma\le k^{-1}$ and
$2^m=k^{o(1)}$.

Choose an $r\times r$ minor of maximum absolute determinant. Let $p_i$
initially consist of the entries of row $i$ on the selected columns divided by
$\sqrt r$. Each $\norm{p_i}=1$, and Cramer's rule writes any column in the
unscaled column basis with coefficients of magnitude at most one.

Give each initial variable grade one. We will append variables with assigned
positive integer grades. Grade is additive on products. For a multi-index
$\nu$ of ordinary degree $l$, write $p_\nu(z)=\sqrt{l!/\nu!}\,z^\nu$.
These are coordinates of $z^{\ot l}$ in an orthonormal symmetric basis.
Ordinary coefficient norms below refer to this basis.

At stage $j$ for anchor $x$ and column $y$ minimize the ordinary coefficient
norm of $U(t_jz)/t_j^E$ over polynomials of grade at most $G_j$ with no
constant term satisfying
\begin{equation}\label{eq:rowfit}
       U(\sqrt h(p_i-p_x))=\gamma(F_{iy}-F_{xy})\qquad\text{for every }i .
\end{equation}
Denote the final minimizer by $U_j$ and its scaled norm by $a_j$.
At stage zero the linear fit gives $a_0\le\gamma r T^{1-E}/\sqrt h=1$.
At entry to stage $j$, degree $l$ of the preceding scaled polynomial gains
a factor $R^{E-l}$, so the minimum is at most $R^{E-1}a_{j-1}$.

Appending variables preserves every fit by extending it by zero. The new
minimum is the orthogonal projection of any feasible coefficient vector
onto the span of the new evaluations. In particular the squared change
equals the drop in squared norm. For fixed points the minimizing coefficients
are linear in the target column.

\subsection{The stage at which a fit fails}
Make no appends at stage one. At each stage $j\ge2$ freeze the preceding
stage's final variables as the \emph{base}. Each anchor carries its surviving
column law, initially $\nu$. Run up to
$N_*=\lceil100D\log R/\eta^2\rceil$ cycles simultaneously at all active
anchors. An anchor that finishes early receives zeros in subsequent arrays
of this stage. Points remain common to all interpolation problems.

At cycle entry let $a$ be the current minimum and let $\psi$ be its scaled
coefficient vector divided by $a$ when $a>0$. Call a column qualified when
$a\ge T^{-1}$ and $a_{j-1}\le2a$. For such a column put
\[
 W(z)=\frac{U_{j-1}(t_jz)}{at_j^E},\qquad
 \theta=\frac{\gamma F_{xy}}{at_j^E}.
\]
The degree $l$ coefficient has norm at most $2R^{E-l}$. Projection and
the sign identity $F_{iy}^2=F_{xy}^2$ give
\begin{equation}\label{eq:sign}
 \ip{\psi}{W}=1,\qquad W^2+2\theta W=0
       \quad\text{on }z_i=\sqrt h(p_i-p_x)/t_j\text{ in base variables}.
\end{equation}
The pairing uses ordinary coefficients with zero extension.

Each cycle first restricts the column law by Lemma~\ref{lem:sample} as
specified below, then appends coordinates. A column is good if $a<T^{-1}$
or its minimum coefficient vector changes by at most $\eta a$. If at least
half the restricted mass is good, keep the good columns outside an exceptional
set of mass at most $1/4$ defined in Section~\ref{sec:verify} and finish this
anchor for the stage. Otherwise keep the failures and continue up to the cap.
At the cap carry the surviving law into the next stage.

We claim that every final surviving pair satisfies
\begin{equation}\label{eq:target}
                          a_m\le R^E 2^{1-m}.
\end{equation}
Suppose otherwise and maximize $2^j a_j$ over this pair's stages. Then $j>1$,
$a_{j-1}\le2a_j$ and $a\ge a_j>2^{-m}>T^{-1}$ throughout that stage.
Thus the pair qualifies and $|\theta|\le2^m/k\le L^{-10}$.
Each retained failure reduces the squared minimum by a factor at most
$1-\eta^2$. If all cycles failed, the entry bound gives
$a_j\le R^{E-1}a_{j-1}\exp(-N_*\eta^2/2)<a_{j-1}/2$ for positive
$a_{j-1}$, and a zero entry stays zero. Hence the pair finishes on a good
cycle. We construct the four incompatible conditions of Proposition~\ref{prop:heat}
on that cycle.

\subsection{Splitting the polynomial and defining the maps}
Write $G=G_j$. Set
\[
 g_0=\lfloor G/(100D^2)\rfloor,\quad b_u=\lfloor G/2\rfloor-2Dug_0,
 \quad d_l=\frac{8^{-l}}{1+l},\quad \beta_u=\frac1{10^6u^2}.
\]
Use the positive-degree base monomials $d_l p_\nu$ through grade $g_0$
as an orthonormal basis of $V$ and adjoin the unit. Multiply by discarding
grades above $g_0$. This is associative because grades cannot decrease.
In ordinary symmetric coordinates multiplication of fixed homogeneous degrees
is symmetric projection. For output degree $l$, Cauchy--Schwarz bounds the
squared operator norm in the damped basis by
\[
 \sum_{i=0}^l(d_id_{l-i}/d_l)^2
 \le\sum_{i=0}^l\big((1+i)^{-1}+(1+l-i)^{-1}\big)^2<16 .
\]
Different total degrees have orthogonal input spaces.

Write $\Delta_s P$ for the part of $P(z_1+\cdots+z_s)$ using every argument
with positive degree. Put $T_s=\Delta_s W$ in the damped basis for qualified
columns and zero otherwise. We have $2G_{j-1}\le g_0$. Splitting degree $l$
costs at most $s^l$ by the multinomial formula, and changing basis costs
at most $16^l$. Thus
\[
              \norm{T_s}\le2R^E\sum_{l\ge s}(16s/R)^l ,
\]
which implies (i). Also the sum of ordinary degree norms of $W$ weighted
by $\beta_u^{-l}$ is at most $B$ for every $u$.

At each active anchor apply Lemma~\ref{lem:sample} to
\[
          u_y=(T_1(y),\ldots,T_D(y))/c_0,\qquad c_0=1+\sqrt D B .
\]
This list lies in the unit ball. Each component spans at most $r$ dimensions
by linearity of the preceding fit before columnwise scaling and zeroing.
Thus $\log N=O(\log r)=o((\log k)^2)$. Fix the resulting law for this cycle.

\paragraph{Local evaluation spaces.}
Use $e_{\max}=4D+2$ rounds of appends. At index $e$ the local variables are
the base and the first $e$ rounds of this cycle. Earlier cycles of the same
stage remain in \eqref{eq:rowfit} but are excluded from the local variables.
For order $u$, use moment coordinates $\beta_u^l p_\nu$ of positive degree
through grade $b_u$ in the local variables. Let $L_{u,e}$ have as columns
their evaluations at the local differences $\sqrt h(p_i-p_x)/t_j$.
With the dependence on $x$ suppressed, set
\[
 P_{u,e}(s)=L_{u,e}(L_{u,e}^*L_{u,e}+sI)^{-1}L_{u,e}^*,\quad
 y_e=\rho^{4^{e_{\max}-e}},\quad s_e=y_e^2,\qquad 0<\rho<1.
\]
These are positive contractions. All earlier moment spaces embed by zero
extension into later ones.

Define $\cA_u^*$ on one moment and $u$ external factors by restricting the
moment polynomial to the base, taking $\Delta_u$, and multiplying by the
external factors slotwise. It is a contraction because
$\sum_{l\ge u}4^u(16u\beta_u)^l<1$. Its adjoint $\cA_u$ is zero extended
on later moment coordinates. Put
\[
 e_u=2(2D-u)+2,\qquad
 \Phi_u=(I-P_{u,e_u}(s_{e_u}))^{1/2}\cA_u ,
\]
where the square root acts only on the moment. This gives \eqref{eq:module}
and permutation symmetry.

For $f<e_i$ the squared operator of $(I-P_{i,f}(y_f))\cA_i$ is bounded
by $\Phi_i^*\Phi_i$. Indeed the quadratic form of $I-P_{i,f}(s)$ at $w$
equals $\min_v(\norm{w-L_{i,f}v}^2+s\norm v^2)$. Adding coordinates with
zero target and increasing $y_f$ to $s_{e_i}$ only increases the minimum.
Also $(I-P)^2\preceq I-P$.

For $a+b=u$ use $e=e_u$, $f_a=e$, $f_b=e+1$, distinguishing the positions
if the sizes coincide. Both indices are strictly less than their respective
$e_i$. Set $U_i=P_{i,f_i}(y_{f_i})\cA_i$, $V_i=\cA_i-U_i$.
Define $\cL_{a,b}^*$ by first applying the order $u$ residual square root,
then taking $\Delta_2$ of the resulting moment into the two moment spaces,
retaining the external indices. Extend the second block to index $e+1$ by
zero. The degree $l$ cost is at most
\begin{equation}\label{eq:beta}
 \beta_u^l\sum_{i=1}^{l-1}\binom li\beta_a^{-i}\beta_b^{-(l-i)}
 \le\left(\frac{a^2+b^2}{(a+b)^2}\right)^l
 \le(1-1/(2D))^l .
\end{equation}
Different total degrees are orthogonal and $b_u\le b_a,b_b$. Splitting
first into two groups and then within each group retains exactly the terms
using all $u$ arguments. This proves \eqref{eq:factor}.

\subsection{Simultaneous appends at all anchors}\label{sec:append}
Let $\alpha=k^{-1/8}$ and choose a grid on $[0,1]$ of mesh at most $L^{-20}$
with at most $2+L^{20}$ points. At every active $x$ fix matrices $C_{x,s}$
with $r$ columns such that
\[
 C_{x,s}C_{x,s}^*=\E_y[(T_s(y)/c_0)(T_s(y)/c_0)^*],\qquad
 \norm{C_{x,s}}_{\HS}\le1 \quad (s\le D).
\]
These exist by the span bound. Expectations use the fixed restricted law.
Use zero matrices at inactive anchors.

Start with proposed contractions $H_{x,s,t}$ on $V^{\ot s}$ at grid times.
At round $e+1$, for every nonempty $I\subseteq[s]$ of size $a$, form
\begin{equation}\label{eq:array}
      Y_{x,e,a,s,t}=P_{a,e}(y_e)\cA_a H_{x,s,t} C_{x,s}.
\end{equation}
Here $\cA_a$ acts on the slots in $I$, which we suppress in the notation
for $Y$. Unused slots are additional external indices. Append to $p_x$ all
entries of $\alpha Y_{x,e,a,s,t}$. Each coordinate records the stage, cycle,
round, time, tensor order $s$, active subset $I$, column position, moment
monomial and external monomials. All anchors use the same coordinate names,
so the difference of two such arrays is a block of row differences.
A coordinate has grade equal to the
sum of its moment and external grades, between one and $b_a+Dg_0\le G$.
Each array contributes at most $\alpha^2$ to squared radius.

For fixed $\rho>0$ these rounds depend continuously on the proposals.
Recompute $A_s$ from the resulting points and send each proposal to
$e^{-tA_s}$. Brouwer's theorem on the finite product of compact convex
contraction balls gives a fixed point. Pass along one converging subsequence
as $\rho\downarrow0$ for all arrays, points and contractions. Dimensions are
fixed and all these objects are bounded. Use the limiting points in the
actual minimizations. The identities and operator inequalities persist.
Moreover
\[
        \norm{(I-P_{u,e}(s))^{1/2}L_{u,e}}_{\op}\le\sqrt s
\]
by singular value decomposition. For $s=y_e$ or $s=s_e$, let $\bar P$
and $\bar L$ denote the limits of $P_{u,e}(s)$ and $L_{u,e}$ along this
subsequence. Since $s\to0$,
\[
        (I-\bar P)^{1/2}\bar L=0,\qquad \bar P\bar L=\bar L .
\]
Thus the limiting residual annihilates every limiting evaluation, while
$\bar P$ fixes it. We need no continuity of the projection onto a moving span.

\subsection{Testing two independent columns}\label{sec:indep}
Fix $a+b=u$, $e=e_u$, $a\le s\le D$, $b\le l\le D$, active slots and a
grid time $t$. We claim that at any active anchor, in the limit,
\begin{equation}\label{eq:indep}
 \E_{y,y'}\left\|Q_{a,b}\left(\frac{Z_s(t;y)}{c_0}\ot
          \frac{Z_l(t;y')}{c_0}\right)\right\|^2
       \le \frac{D^{O(1)}t_j^2}{\alpha^2 h}\le k^{-1}
\end{equation}
for independent $y,y'$. We give the details of translating the evaluations,
since a bound on each scalar test separately could lose the dimension of
the coefficient space.

Before passage to the limit, write $Y_i=Y_{i,e,a,s,t}$ for every row $i$
and $Y'=Y_{x,e+1,b,l,t}$. Let $A,B'$ denote their respective full external
indices and $p,q$ their column positions. Interpret $Y_i[\cdot,A,p]$ as a
functional $\Lambda_{i,A,p}$ on ordinary polynomials through grade $b_a$ by
dividing degree $d$ coefficients by $\beta_a^d$ before pairing and ignoring
constants. Define $\Lambda'_{B',q}$ from $Y'$ analogously using $\beta_b$.
The first functional is a linear combination of evaluations on differences
from $i$, balanced at zero to kill constants. Before balancing, the combining
vector has norm at most $1/\sqrt{y_e}$ by \eqref{eq:array} and the singular
value bound on the regularized inverse. The second has bound
$1/\sqrt{y_{e+1}}$.

Take an arbitrary unit test $D_0$ in the output space, including unused slots.
Form the polynomial array $P_{A,B'}$ with ordinary degree $d$ coefficients
\[
          \beta_u^d[(I-P_{u,e}(s_e))^{1/2}D_0]_{d,A,B'} .
\]
It has no constant, grade at most $b_u$, and joint evaluation norm at most
$\sqrt{s_e}$ on the index-$e$ differences from $x$. Let $w_i$ be the
difference from $x$ to $i$ at this index and scale. Translating differences
from $i$ by $w_i$ gives differences from $x$. Thus, suppressing indices,
\[
             \Lambda_i[P(w_i+z)-P(w_i)]
                    =O_{\rm inst}(\sqrt{s_e/y_e}),
\]
where constants may depend on the fixed instance but are uniform in $\rho$
and $D_0$. Subtract $\Lambda_x[P(z)]$, which has the same bound, and
decompose the result as
\begin{equation}\label{eq:translate}
 \Lambda_x[\Delta_2P(z,w_i)]
       +(\Lambda_i-\Lambda_x)[P(w_i+z)-P(w_i)] .
\end{equation}

The second term is a polynomial in the enlarged index-$(e+1)$ difference.
Indeed $Y_i[\nu,A,p]-Y_x[\nu,A,p]$ equals $t_j/(\alpha\sqrt h)$ times
the corresponding new difference coordinate. For a degree $d$ term split
off $d_1\ge1$ variables in $z$ and replace their monomial by that one
coordinate, leaving $d-d_1$ old factors. This includes $d_1=d$. The grade
increases by at most $Dg_0$, so it is at most $b_u+Dg_0\le b_b$.
The polynomial vanishes at zero. Apply $\Lambda'_{B',q}$ to both terms of
\eqref{eq:translate} and sum over external indices. The resulting matrix in
$p,q$ has Frobenius norm
\[
 O_{\rm inst}\!\left(\sqrt{\frac{s_e}{y_e y_{e+1}}}\right)
       =O_{\rm inst}(y_e^{3/8})=o(1),
\]
since $s_e=y_e^2$ and $y_{e+1}=y_e^{1/4}$.
The first term is precisely the pairing of $D_0$ with
$\cL_{a,b}(Y_x\ot Y')$, retaining unused slots. Thus the two linear maps
of $D_0$ cancel in the limit.

For fixed $d,d_1$, the Hilbert--Schmidt norm of the second map is at most
\begin{equation}\label{eq:reindex}
 \frac{t_j}{\alpha\sqrt h}\binom d{d_1}
       \beta_u^d\beta_a^{-d_1}\beta_b^{-(d-d_1+1)}\norm{Y'}_{\HS}.
\end{equation}
To verify this, read its adjoint before recombining the split monomial.
Each entry of $Y'$ used here reads one newly appended variable and
$d-d_1$ previous ones. The new variable uniquely identifies $\nu,A,p$,
and $B',q$ are present already. Thus these entries form a subarray of
$Y'$ rearranged without repetition. Inserting the distinct new variable in
ordinary coordinates contributes $1/\sqrt{d-d_1+1}\le1$. Recombination
costs at most $\binom d{d_1}$ by symmetric projection, and the residual
square root is contractive. This proves \eqref{eq:reindex} for the entire
array. By the binomial bound in \eqref{eq:beta}, now including $d_1=d$,
summing costs at most $\beta_b^{-1}\sum_{d\ge1}(1-1/(2D))^d=D^{O(1)}$
beyond the scale factor.

The squared Hilbert--Schmidt norm of the first map in the limit is the left
side of \eqref{eq:indep}. Indeed expansion in the two covariance factors
$C_{x,s}C_{x,s}^*$ and $C_{x,l}C_{x,l}^*$ gives precisely the independent
expectation, since the proposals are fixed points. Now $h/t_j^2\ge k^2$
and $\alpha^2=k^{-1/4}$, proving \eqref{eq:indep}.

\subsection{Verifying the heat hypotheses}\label{sec:verify}
The test in \eqref{eq:indep} is a contraction on two copies of $u_y$,
using component selection, the heat operators, and $Q_{a,b}$.
Lemma~\ref{lem:sample} bounds its repeated-column second moment by
$k^{-1/1024}$. By Markov's inequality and a union bound, the mass on which
any unnormalized grid norm exceeds $L^{-11}$ is at most
\[
                (2+L^{20})D^4 4^D c_0^4 L^{22} k^{-1/1024}<1/4 .
\]
This defines the exceptional set used in the stopping rule. For $s\le D$,
\eqref{eq:flow} gives $\norm{A_s}_{\op}\le 2^D L^5$ and hence
$\norm{\dot Z_s(t)}\le 2^D L^5 B$. Differentiating the two factors bounds
the change in the tested norm between adjacent grid points by
$2^{D+1}L^5B^2 L^{-20}$. Thus (iv) holds on every surviving good column.

For (ii), restrict $\psi$ to base monomials through grade $g_0$ and multiply
its degree $l$ coordinates by $d_l$ to get $v$. Then $\norm v\le1$ and
$\ip v{T_1}=1$ by \eqref{eq:sign}. The minimum after the cycle divided
by the starting norm $a$ differs from $\psi$ extended by zero by at most
$\eta$. Restrict both vectors to the local variables at $e_1$ through
grade $G$ and multiply by $d_l$ in degree $l$. The first is a combination
of damped evaluations, by the projection description of the minimum.
The second differs from the zero extension of $v$ only on base terms of
grade above $g_0$. Such terms have degree at least
$g_0/G_{j-1}\ge D^8/200$, so their damped norm is at most $\eta$.

Extend the order-one map $\cA_1$ to this larger space by allowing local
moment monomials in the synthesis, with external factors still on the base.
The same contraction estimate applies. On damped evaluations each external
column of the resulting array is a moment evaluation times the value of the
external monomial, since $b_1+g_0\le G$. The limiting residual kills these
columns. On the zero extension of $v$ the map agrees with $\cA_1$ by
nonnegative grades. This gives $\norm{\Phi_1v}\le3\eta$.

For (iii) use $W^2+2\theta W$ in moment coordinates, dividing its ordinary
degree $l$ coefficients by $\beta_s^l$ and extending by zero to index $e_s$.
Its grade is at most $2G_{j-1}\le\min(g_0,b_s)$ and its norm is at most
$B^2+2|\theta|B$ by the weighted degree bound and symmetric multiplication.
It vanishes on the fixed base differences by \eqref{eq:sign}, so the residual
square root fixes it even before taking limits. Synthesis with external
constants gives exactly (iii), since the two factors must together use every
argument of the split. Together with (i) this contradicts
Proposition~\ref{prop:heat}, establishing \eqref{eq:target}.

\subsection{Accounting for the coordinates and restrictions}
For each anchor the total cost is $O(mN_*kJ)\le kL^{10}$. Each preparation
costs $O(kJ)$ and subsequent conditioning costs at most $\log4$.
There are at most $L^{31}$ arrays per row, counting stages, cycles, rounds,
times, orders and subsets, since $N_*=L^{8+o(1)}$ and $2^D=L^{o(1)}$.
Their total added squared radius is at most $L^{31}\alpha^2=o(1)$.

To count coordinates, suppose there are at most $r^{Ci}$ variables of
grade $i$ with $C\ge1$. A new grade-$i$ variable records a moment and at
most $D$ external monomials. Order their factors, record a composition of
$i$ and put cuts between monomials, allowing empty ones. This gives at most
$2^i(i+1)^{D+1}$ descriptions before naming the factors, which costs at
most $r^{Ci}$. All remaining indices, including the covariance position,
cost at most $rL^{31}=r^{O(1)}$. As $D=o(J)$, the exponent $C$ grows by
at most an absolute constant per round. Count the same round of all cycles
of a stage together. The coordinate names depend only on the base and
earlier rounds of their own cycle, even though the values can depend on
earlier cycles. Hence
\[
 \log n_0=O((1+mD)G_mJ),\qquad
 \log G_m=10m\log D+O(\log J)=O(J/E).
\]
Finally $t_m=1$. Undoing the multiplier $\gamma$ gives ordinary coefficient
norm at most $R^E2^{1-m}/\gamma\le2kR^{2E}$. Taking $a=hG_m$ in
\eqref{eq:fit} multiplies degree $l$ coefficients by
$\sqrt{l!}/G_m^{l/2}\le1$. All four parameters are bounded by $k^{O(1)}$,
as required for Proposition~\ref{prop:fit}. \hfill$\square$

\section{Comparing independent and repeated samples}\label{sec:sampling}
We prove Lemma~\ref{lem:sample}. A test can easily distinguish equal labels
from independent ones on a list of orthogonal vectors. The restriction in the
lemma must remove such examples without knowing the test. We first obtain
exponential tails for independent labels. If the repeated-label response
is large, partial matchings amplify the gap on many copies. We then compare
the two experiments on a suitable spectral subspace.

\subsection{A restriction chosen by entropy}
Given unit-ball vectors $v_i$ and $K>1$,
pad each with one coordinate to obtain a unit vector $w_i$. Among all
positive-probability events minimize
\[
 S(C)+\frac{\text{cost of the event}}K,\qquad
 C=\E[w_iw_i^*],\qquad S(C)=-\tr(C\log C)
\]
using the conditional law. The chosen event costs at most
$K\log(1+\dim\operatorname{span}\{v_i\})$ by comparison with the original
law. For every further event $B$ of conditional cost $b$ and contraction $D_0$,
\begin{equation}\label{eq:cond}
        \E_B\norm{D_0v_i}^2\le2\E\norm{D_0v_i}^2+2(1+b)/K .
\end{equation}

Indeed work on the support of $C$. For a density matrix $C'$ on this support,
\[
 \norm{\sqrt{C'}-\sqrt C}_{\HS}^2
      \le-\tr(C'\log C)-S(C').
\]
Expand in the two eigenbases and sum $a\log(a/b)-a+b\ge(\sqrt a-\sqrt b)^2$
against the squared overlaps. Put $a_i=-\ip{w_i}{(\log C)w_i}$.
Deleting an atom of current mass $p<1$ gives moment $C_-$ satisfying
\[
 \frac{\log(1-p)}K\le S(C_-)-S(C)
             \le\frac p{1-p}(S(C)-a_i).
\]
It follows that $a_i\le S(C)+1/K$, also true for a sole atom. For the
conditional moment $C'$ on $B$, optimality gives $S(C')\ge S(C)-b/K$.
Thus the squared distance of the square roots is at most $(1+b)/K$.
Apply $D_0$ ignoring the padding and use the squared triangle inequality
to obtain \eqref{eq:cond}.

On this law let $g(i,j)=\norm{Q(v_i\ot v_j)}^2$ for a contraction $Q$ with
independent mean at most $1/K$. Both $g(i,\cdot)$ and $\E_jg(\cdot,j)$ are
squared contraction norms, the latter by a weighted direct sum. Applying
\eqref{eq:cond} to upper level sets first bounds $K\E_j g(i,j)$ by $4+2s$
outside mass $e^{-s}$. For every remaining $i$ apply it again in $j$. Thus
\begin{equation}\label{eq:mgf}
 \Pr\{Kg(i,j)>10+6s\}\le2e^{-s}\quad(s\ge0),\qquad
 \E_{i,j} e^{Kg(i,j)/64}\le2 ,
\end{equation}
where the integral bound is $e^{10/64}(1+12/58)<2$.

\subsection{Finding a low-rank projection}
Use this restriction on the list $u_i$ at $K=k$. This is the only restriction
in the conclusion. Fix a test $Q$ meeting the premise and write $g(i,j)$
for its squared response. Put $k=\kappa^4$ and $\delta=\kappa^{-1/128}$.
Suppose $\E_i g(i,i)>\sqrt\delta=k^{-1/1024}$. On an event of mass at least
$\sqrt\delta/2$, we have $g(i,i)\ge\sqrt\delta/2$. Within it apply the
preceding entropy restriction to $d_i=u_i\ot u_i$ at $K=\kappa$ to obtain
a law $\nu$. These further restrictions serve only the contradiction.
Jensen's inequality and \eqref{eq:mgf} for the first law give
\[
 \E_{\nu,\nu}g(i,j)
 \le\frac{64}k\left(\log2+2\log(2/\sqrt\delta)+2\kappa\log(1+N^2)\right)
 \le\kappa^{-5/2}.
\]

Partition the positive spectrum of $C_u=\E_\nu[u_i u_i^*]$ into dyadic
intervals $(\alpha/2,\alpha]$ starting at one and retaining upper endpoints
at least $\kappa^{-3}/N$. The omitted mean squared norm is at most
$\kappa^{-3}$. Among $O(\log(N\kappa))=O((\log\kappa)^2)$ intervals there
are two, with projections $E_1,E_2$ and endpoints $\alpha,\beta$, such that
\[
 a_i=E_1u_i,\qquad b_i=E_2u_i,\qquad
                \E_\nu\norm{Q(a_i\ot b_i)}^2\ge3\delta .
\]
Indeed start with root mean square at least $\delta^{1/4}/\sqrt2$, subtract
$2\kappa^{-3/2}$ for the omissions, and divide by the number of ordered
interval pairs by the triangle inequality.

Let $\rho=\E_\nu (a_i\ot b_i)(a_i\ot b_i)^*$,
and let $P$ project onto its eigenvalues at least $\kappa\alpha\beta$.
Since $C_u\ot C_u\succeq(\alpha\beta/4)(E_1\ot E_2)$, we have
$\tr((E_1\ot E_2)Q^*Q)\le4\kappa^{-5/2}/(\alpha\beta)$.
The discarded response $\tr(\rho(I-P)Q^*Q)$ is at most $4\kappa^{-3/2}$.
Consequently
\[
 p_i=\norm{P(a_i\ot b_i)}^2,\qquad \E_\nu p_i\ge2\delta,\qquad
 \rank P\le1/(\kappa\alpha\beta).
\]
Condition on $p_i\ge\delta$, of mass at least $\delta$, to obtain $\pi$.
Keep $P$ fixed. Identify $a\ot b$ with $ab^*$ and write $H_i$ for the
matrix of $P(a_i\ot b_i)$. Take a top singular pair $\xi_i,\upsilon_i$
and singular value $\sigma_i$. Since $\sigma_i\ge a_i^*H_i b_i=p_i$,
$C_i=H_i/\sigma_i$ satisfies
\begin{equation}\label{eq:witness}
 C_i\upsilon_i=\xi_i,\quad C_i^*\xi_i=\upsilon_i,\quad
 \norm{C_i}_{\op}=1,\quad \norm{C_i}_{\HS}^2\le\delta^{-1},\quad
 P\vecop C_i=\vecop C_i .
\end{equation}

For $f(i,j)=\norm{P(\xi_i\ot\upsilon_j)}^2$ we obtain
\begin{equation}\label{eq:mom}
          \E_{\pi,\pi}f(i,j)^l\le2\delta^{-2}l!(64\delta^{-4}/\kappa)^l
                   \qquad(l\ge1).
\end{equation}
In fact $G(i,j)=\tr(P(H_iH_i^*\ot H_j^*H_j))$ is a squared contraction
norm on $d_i\ot d_j$. Apply $P(E_1\ot E_2)$ to each input and $P$ across the
first index of $i$ and second of $j$, keeping both unused indices.
The second marginal is $(H_j^*H_j)^\top=H_j^*H_j$ since the matrices
are real. As a spectral projection of $\rho$, $P$ commutes with $\rho$,
so $P\rho P\preceq\rho$. Taking partial traces gives
$\E_\nu H_iH_i^*\preceq\alpha I$ and $\E_\nu H_i^*H_i\preceq\beta I$.
Hence $\E_{\nu,\nu}G\le\alpha\beta\rank P\le1/\kappa$.
Apply \eqref{eq:mgf} on $\nu$ and use $f\le\delta^{-4}G$ on $\pi$,
paying at most $\delta^{-2}$ for the two restrictions.

\subsection{Amplification by partial matchings}
Put $z_i=\xi_i\ot\upsilon_i$ in the product of the two spectral spaces, of
dimension $n\le N^2$. For a power of two $\kappa^{1/8}\le t\le\kappa^{1/4}$
let $l=t/4$. In two groups of $t$ copies, let $\Pi$ symmetrize the whole
slots within each group separately. On the first $l$ positions apply $P$
between the first index in group one and the second in group two.
This defines an orthogonal projection $A$. Put $B=A\Pi$.

For $w_i=z_i^{\ot 2t}$ replace each of these $l$ tested pairs of factors by
$\vecop C_i$ to obtain $q_i$. Then
\begin{equation}\label{eq:dual}
 \ip{q_i}{Bw_i}=1,\qquad \norm{q_i}^2\le\delta^{-l},\qquad
              \norm{B^*q_i}^2\le(1-1/16)^{1-\delta^{-1}}.
\end{equation}
The first two assertions follow from \eqref{eq:witness}. For the last,
$Aq_i=q_i$, and $\Pi q_i$ averages over uniform partial matchings of size $l$
between the two groups. Its squared norm is the expected inner product for
two independent matchings, one of which we fix by symmetry. In their union
every alternating path contributes one by \eqref{eq:witness}. Each cycle of
length $2h$, including doubled edges, contributes
$\tr((C_i^*C_i)^h)\le\delta^{-1}$.

Let $Z$ count cycles. Expand $x^Z$ for $x\ge1$ by marking any subset of cycles
with weight $x-1$ per cycle. If these use $m$ edges of the fixed matching,
choose those edges and permute them to prescribe their partners. The total
permutation weight is the rising factorial $(x-1)^{\overline m}$ by insertion
into cycles. The probability of the prescribed edges is $(l)_m/(t)_m^2$.
Thus
\[
 \E x^Z=\sum_{m=0}^l\frac{(l)_m^2}{(t)_m^2}
                    \frac{(x-1)^{\overline m}}{m!}
       \le(1-(l/t)^2)^{1-x}.
\]
Take $x=\delta^{-1}$. The important feature of \eqref{eq:dual} is that
the last bound is independent of the number of tests.

\subsection{Concentration for one label}
Let $\varepsilon=1/\kappa$, $L_0=\log(n/\varepsilon)$ and
\[
 R_s=\E_{i\sim\pi}\big((1-\varepsilon)z_i z_i^*+\varepsilon I/n\big)^{\ot s},
 \qquad X_s=-\log R_s,\qquad R_0=1 .
\]
For $v=z_i^{\ot s}$ put $m_s(i)=\ip v{X_s v}\in[0,sL_0]$.
The spectral law at $v$ assigns each eigenvalue the squared norm of the
corresponding projection of $v$. We claim
\begin{equation}\label{eq:concentration}
       \Pr_v\{|X_s-m_s(i)|>a\}\le2\exp(1-a/(8L_0\sqrt s)).
\end{equation}
Fix a slot $j$, place $Y=I_j\ot R_{s-1}$ accordingly, and let $P_j$ project
onto $z_i$ in this slot. We have $e^{-L_0}Y\preceq R_s\preceq Y$, and $Y$
commutes with $P_j$. In the strip $|\operatorname{Re}z|\le1/2$,
\[
          \norm{R_s^zP_jR_s^{-z}}_{\op}\le e^{L_0|\operatorname{Re}z|}.
\]
At real part zero this follows by unitarity. At $1/2$ insert $Y^{-1/2}$
and $Y^{1/2}$ around $P_j$, using
$\norm{R_s^{1/2}Y^{-1/2}}_{\op}\le1$ and
$\norm{Y^{1/2}R_s^{-1/2}}_{\op}\le e^{L_0/2}$. Use adjoints at $-1/2$
and the three-lines theorem on scalar matrix elements on each half-strip.
Cauchy's estimate at radius $1/(2L_0)$ and a geometric sum give
\[
 \norm{[e^{uX_s},P_j]e^{-uX_s}}_{\op}\le8L_0|u|\qquad(|u|\le1/(4L_0)).
\]
Since $I-vv^*\preceq\sum_j(I-P_j)$ and $P_jv=v$, the variance of $e^{uX_s}$
under the spectral law is at most
$\sum_j\norm{[e^{uX_s},P_j]v}^2\le64sL_0^2u^2\ip v{e^{2uX_s}v}$.
For $F(u)=\log\ip v{e^{uX_s}v}$, apply this at $u/2$ to obtain, for
$|u|\le1/(8L_0\sqrt s)$,
\[
 F(u)\le2F(u/2)+32sL_0^2u^2\le u m_s(i)+64sL_0^2u^2 .
\]
The second inequality follows by iteration at zero. Exponential Markov
bounds at the two endpoints give \eqref{eq:concentration}.

\subsection{Comparing the two experiments}
Set $\Sigma=R_t\ot R_t$. The projection $\Pi$ commutes with $\Sigma$, so
\begin{align}
 \tr(\Sigma B^*B)&\le\tr(\Sigma A)\le \E_{\pi,\pi}(f(i,j)+2\varepsilon)^l
 \nonumber\\
 &\le2\delta^{-2}(64l\delta^{-4}/\kappa+2\varepsilon)^l
       \le\kappa^{-0.65l} .\label{eq:small}
\end{align}
Given the labels, the disjoint tests are independent and mixing increases
each success probability by at most $2\varepsilon$. The last line uses
\eqref{eq:mom}, the $L^l$ triangle inequality, and $l\le\kappa^{1/4}$.

By the dimension assumption, $L_0\le10^{-5}(\log\kappa)^2$ for large $\kappa$.
For each $i$, some allowed dyadic $t$ satisfies
\[
          2m_t(i)-m_{2t}(i)\le h,\qquad h=t\log\kappa/1000 .
\]
Indeed the sum of the left sides divided by $t$ telescopes to at most $2L_0$
over at least $(\log\kappa)/8$ scales. Choose a common $t$ by averaging and
bin $m_{2t}(i),2m_t(i)$ into intervals of length $h$ with lower endpoints
$a,b$. Both quantities are in $[0,2tL_0]$, so a pair of bins retains a set
$E_0$ of mass $\Omega((1+\log\kappa)^{-3})$ satisfying the inequality.
In particular $b\le 2m_t(i)\le m_{2t}(i)+h\le a+2h$ for $i\in E_0$.
We need only this upper bound on $b-a$, which may be negative.

Project by $U$ onto eigenvalues of $R_{2t}$ at most $e^{-a+h}$ and by $V$
onto eigenvalues of $\Sigma$ at least $e^{-b-2h}$. By \eqref{eq:concentration},
for $i\in E_0$,
\[
          \norm{w_i-VUw_i}\le C\exp(-c h/(L_0\sqrt t)).
\]
Use threshold $h/2$ separately in the two groups for $V$ and
$I-VU=(I-V)+V(I-U)$. Here $h/(L_0\sqrt t)=\Omega(\kappa^{1/16}/\log\kappa)$
whereas $\log\norm{B^*q_i}\le O(\kappa^{1/128})$. Use the last bound of
\eqref{eq:dual} to control the error, and only then use the bound on
$\norm{q_i}$ itself. We get $|\ip{q_i}{BVUw_i}|\ge1/2$ and
$\norm{BVUw_i}^2\ge\delta^l/4$.

The unmixed term gives $\E_\pi w_iw_i^*\preceq(1-\varepsilon)^{-2t}R_{2t}$.
Since $VUR_{2t}UV\preceq e^{-a+h}V$ and $V\preceq e^{b+2h}\Sigma$,
\[
 \pi(E_0)\delta^l/4\le\E_\pi\norm{BVUw_i}^2
     \le(1-\varepsilon)^{-2t}e^{5h}\kappa^{-0.65l}
\]
by \eqref{eq:small}. This is impossible as $5h=0.02l\log\kappa$,
$\delta^l=\kappa^{-l/128}$ and $t\le\kappa^{1/4}$.
This proves Lemma~\ref{lem:sample}. \hfill$\square$

\section{Extracting a rectangle from local fits}\label{sec:transfer}
We prove Lemma~\ref{lem:transfer}. The good sets $E_x$ of columns satisfying
\eqref{eq:fit} may vary with $x$. We use Gaussian interpolation between
anchors as in Song and Zhang \cite[Section~3.4]{SZ}. Their Lemma~3.11
assumes a prediction guarantee under one column law for all anchors. Here
we select anchors while keeping enough columns in the intersection of their
good sets. Throughout this section write $h$ for the parameter $a$ in
\eqref{eq:fit} and $n=16+r^2+n_0$, so $\ell=\log_2 n$.

\subsection{A coupling and a cluster of columns}
Given points $w_i$ of norm at most $R$ in dimension at most $n$, a positive
probability vector $p$ and a scale $L>0$, set
\[
 K_{ij}=\sqrt{p_ip_j}\exp(-\norm{w_i-w_j}^2/(2L)),\qquad
 C=K^{1/2},\qquad \pi_{ij}=C_{ij}^2 .
\]
The unweighted kernel is the Gram matrix of
$\xi_{1/L}(w)=e^{-\norm w^2/(2L)}q_{1/L}(w)$. Hence $K\succeq0$, and both
marginals of $\pi$ equal $p$. For an event $B$ we have
\begin{equation}\label{eq:coupling}
 \pi(B)\ge1/100\quad\Longrightarrow\quad
          (p\times p)(B)\ge\exp(-O((1+R^2/L)\ell)).
\end{equation}
Indeed the squared norms in the homogeneous degrees of each unit feature
form a probability law of mean at most $R^2/L$. Truncate at degree
$m_0=\lceil2000(1+R^2/L)\rceil$. The omitted Gram matrix has trace at most
$1/2000$. Counting all tensor coordinates bounds the retained rank by
\[
 b=\sum_{j=0}^{m_0}n^j\le 2n^{m_0}=\exp(O((1+R^2/L)\ell)).
\]
The top-$b$ spectral truncation $C_0$ of $C$ therefore satisfies
$\norm{C-C_0}_{\HS}^2\le1/2000$ by the variational principle for $K$.
On $B$ its squared entries sum to at least $1/200$ by the triangle
inequality. If $P$ projects onto its range, $C_0^2\preceq K$ gives
\[
       (C_0)_{ij}^2\le p_iP_{jj},\qquad
       \sum_i(C_0)_{ij}^2\le p_j,\qquad
       \sum_{i,j}\frac{(C_0)_{ij}^4}{p_i p_j}\le b.
\]
Cauchy--Schwarz on $B$ proves \eqref{eq:coupling}. Zero-mass labels can
always be omitted in this calculation.

Use the maximum determinant basis from Section~\ref{sec:construct}.
Write $F_{iy}=R_i^*v_y$ where $R_i\in\{-1,1\}^r$ and $\norm{v_y}_\infty\le1$.
Put $z_i=(p_i,R_i/\sqrt r)$, so $\norm{z_i}^2\le5$.
For $a\ge1$ let $J_{x,a}v$ be the minimum norm interpolant of $R_i^*v$
on all $q_a(z_i-z_x)$. A feasible map uses the constant $R_x^*v$ and the
linear coefficient $\sqrt{r/a}\,v$ in the appended coordinates. Projection
onto the evaluation span gives linearity and
\begin{equation}\label{eq:maps}
 R_xR_x^*\preceq J_{x,a}^*J_{x,a},\quad
 \norm{J_{x,a}}_{\HS}^2\le r+r^2/a\le2n,\quad
 \norm{J_{x,h}v_y}\le M+1\quad(y\in E_x).
\end{equation}
The first assertion is evaluation at zero, and the last uses the given
fit plus the constant $F_{xy}$. All maps remain fixed on the original rows.

Let $d=2\lceil100\ell\rceil+1$ and $t=dh$. For any law on $E_x$, there is a
subset of conditional cost $O((1+M^2)\ell^2)$ on which
\begin{equation}\label{eq:cluster}
              \norm{J_{x,t}(v_y-v_{y'})}\le n^{-30}
                         \quad\text{for all }y,y'.
\end{equation}
Indeed put $w_y=J_{x,h}v_y$. Equality of Gram matrices gives an isometry
$U$ on the listed span sending $q_t(z_i-z_x)$ to $q_h(z_i-z_x)^{\ot d}$.
Every difference $u$ of signs satisfies $u=2^{1-d}u^d$. Evaluation gives
\[
       J_{x,t}(v_y-v_{y'})=2^{1-d}U^*(w_y-w_{y'})^{\ot d}.
\]
Thus each scalar coordinate $f_y$ of $J_{x,t}v_y$ in an orthonormal basis
of its range satisfies $f_y-f_{y'}=\ip X{(w_y-w_{y'})^{\ot d}}$ for
some fixed $\norm X\le1$.

Use the coupling on the $w_y$ with $L=1/(16d)$ and $D_f=\diag(f_y)$.
Then
\[
           D_fK-KD_f=CE,\qquad \norm E_{\HS}^2\le d!L^d\le16^{-d}.
\]
For each $y'$ the map $Ce_y\mapsto\sqrt{p_y}\xi_{1/L}(w_y-w_{y'})$
is isometric on the span by translation invariance. Apply its adjoint to
$\sqrt{p_{y'}d!L^d}\,X$ in degree $d$ to obtain column $y'$ of $E$.
This proves the identity by inner products. In an eigenbasis of $C$ the
entries of $D_f C-CD_f$ equal those of $E$ times
$\lambda_i/(\lambda_i+\lambda_j)$, interpreted as zero if both vanish.
It follows that $\E_\pi(f_y-f_{y'})^2\le16^{-d}$.
Sum over at most $r$ coordinates and apply Markov's inequality. With
$\pi$-probability at least $1/2$ the distance is at most $n^{-30}/2$.
Apply \eqref{eq:coupling} in the span of the $w_y$, of dimension at most $r$,
with $R=M+1$. Some ball of this radius centered at a column has at least
the resulting independent mass. Its diameter proves \eqref{eq:cluster}.

\subsection{Transport between anchors}
Write $g_a(u,v)=e^{-a\norm{u-v}^2/2}$. Realize $J_{x,a}$ in the common
span of $\xi_a(z_i)$ with evaluations $g_a(z_i,z_x)R_i^*v$.
Indeed $g_a(z_i,z_x)q_a(z_i-z_x)$ has that same Gram matrix, so this
preserves $J_{x,a}^*J_{x,a}$. For $a>b\ge1$ and $q=ab/(a-b)$,
\begin{equation}\label{eq:transport}
                  g_q(z_i,z_x)J_{i,a}=A_iV_xJ_{x,b}
\end{equation}
for contractions $A_i$ and isometries $V_x$. Take $V_x$ to be the map
$v\mapsto v\ot\xi_{a-b}(-bz_x/(a-b))$. Let $A_i$ be the adjoint of the
isometry sending
$\xi_a(z_j)$ to $\xi_b(z_j)\ot\xi_{a-b}(z_j-az_i/(a-b))$.
The Gram identity follows by translation invariance, and completing the
square in the evaluations gives \eqref{eq:transport}. Taking $i=x$ shows
that $J_{i,a}^*J_{i,a}$ decreases with $a$.

We will use the following trace inequality. For $B,H\succeq0$ and an
orthogonal projection $P$ containing the range of $B$,
\begin{equation}\label{eq:trace}
         (\tr BH)^3\le\norm{BH}_*^2\tr(B\sqrt H P\sqrt H),
\end{equation}
where $\norm{\cdot}_*$ denotes the nuclear norm. On the range of $B$ put
\[
 T=B^{-1/2}(BH^2B)^{1/2}B^{-1/2}
\]
and choose an orthonormal eigenbasis $e_j$ of $T$ there.
For $u_j=B^{1/2}e_j$ we have $\sum_j u_ju_j^*=B$. On this range,
\[
 TBT=B^{-1/2}(BH^2B)B^{-1/2}=B^{1/2}H^2B^{1/2}.
\]
Hence $\norm{Hu_j}^2=e_j^*TBT e_j=\norm{B^{1/2}T e_j}^2$.
Since $T$ is positive semidefinite and each $e_j$ is an eigenvector,
\[
 \sum_j\norm{u_j}\norm{Hu_j}
   =\tr(TB)=\tr\!\big((BH^2B)^{1/2}\big)=\norm{BH}_* .
\]
H\"older's inequality in an eigenbasis of $H$ gives, for $u=u_j$,
\[
 u^*Hu\le(u^*\sqrt H u)^{2/3}\norm{Hu}^{2/3}
     \le(\norm u\norm{Hu})^{2/3}\norm{P\sqrt H u}^{2/3}.
\]
Sum by H\"older and cube to obtain \eqref{eq:trace}.

\subsection{Selecting anchors}
Start with $D=I_r$. Choosing $x$ replaces it by
$D'_x=D+n^{40}J_{x,t}^*J_{x,t}$. For $l=\lceil24\ell\rceil$ set
\[
 \begin{gathered}
 a_j=2t/(1+j/l)\quad(0\le j\le l),\qquad U=D^{-1/2},\\
 B_{ij}=UJ_{i,a_j}^*J_{i,a_j}U,\qquad
 F_i(D)=\sum_{j<l}2^{-j}\tr B_{ij}.
 \end{gathered}
\]
After $u$ choices a row is eligible if $F_i(D)\le h_u=8n(95/96)^u$.
All rows start eligible by \eqref{eq:maps}. Stop at the first $m$ with
$h_m\le n^{-16}$, so $m=O(\ell)$. We claim that under any probability
law $p$ on eligible rows, for $u<m$ independent $i,x\sim p$ satisfy
\begin{equation}\label{eq:eligible}
       \Pr\{F_i(D'_x)\le h_{u+1}\}\ge\rho,\qquad
                     \rho=\exp(-O(t\ell^2)).
\end{equation}

Use the coupling on $z_i$ with $1/L=2tl=a_ja_{j+1}/(a_j-a_{j+1})$.
Write $f_j=\E_p\tr B_{ij}$, $f=\E_p F_i(D)$. For fixed $j<l$ let
$B=\diag_i B_{ij}$ and $H=K\ot I_r$. Then $\norm{BH}_*\le\sqrt{f_j f_{j+1}}$.
Indeed its $(i,x)$ block factors by \eqref{eq:transport} as
\[
     (\sqrt{p_i}A_i^*J_{i,a_j}U)^*
                  (\sqrt{p_x}V_xJ_{x,a_{j+1}}U).
\]
Multiply the two Frobenius norms. Let $P_i$ be the spectral projection
of $B_{ij}$ above $n^{-40}$, $P=\diag_i P_i$. Apply \eqref{eq:trace}
to $PB,H$. We lose at most $rn^{-40}$ trace per block and
$\norm{PBH}_*\le\norm{BH}_*$. Since $\sqrt H=C\ot I_r$, this gives
\[
      (f_j-n^{-39})_+^3\le f_j f_{j+1}\E_\pi\tr(B_{ij}P_x).
\]
We have $B_{xl}\succeq B_{xj}$, so
$\Theta_x=I-(I+n^{40}B_{xl})^{-1}\succeq P_x/2$.
Using $(D'_x)^{-1}=U(I-\Theta_x)U$ yields
\[
 \Delta=f-\E_\pi F_i(D'_x)=\sum_{j<l}2^{-j}\E_\pi\tr(B_{ij}\Theta_x)\ge0.
\]
If $f\ge n^{-16}/2$, then
$\sum_{j<l}2^{-j}f_{j+1}\le2f+2^{1-l}f_l\le3f$ since $f_l\le2n$.
Sum the cube roots with weights $2^{-j}$ and use H\"older to obtain
$(f/2)^3\le f(3f)(2\Delta)$. Hence $\E_\pi F_i(D'_x)\le(47/48)h_u$,
also true if $f<n^{-16}/2$ since $u<m$. Markov's inequality gives
probability at least $1/95$ of eligibility. Apply \eqref{eq:coupling}
with $R^2=5$ to get \eqref{eq:eligible}.

\paragraph{Maintaining a common set of columns.}
Let $\Omega$ be the intersection of the $E_x$ at selected anchors, initially
all columns. For an $m$-tuple $\mathbf y$ let $A(\mathbf y)$ consist of the
currently eligible rows good at every tuple entry. Consider
\[
             W_u=\int_{\Omega^m}\mu(A(\mathbf y))^{2m-u}
                                      \dd\nu^{\ot m}(\mathbf y).
\]
Initially $\E_{\mathbf y}\mu(A(\mathbf y))=\E_{x\sim\mu}\nu(E_x)^m\ge c^m$,
so $W_0\ge c^{2m^2}$. Average $W_{u+1}$ over $x\sim\mu$. For a fixed tuple
with $\mu(A(\mathbf y))=a>0$ count only anchors in this set. They retain
the tuple, and \eqref{eq:eligible} applied to the conditional row law gives
expected retained mass from this set at least $a\rho$. Jensen's inequality
gives a contribution at least $a(a\rho)^{2m-u-1}$. Thus we may select an
anchor with $W_{u+1}\ge\rho^{2m-u-1}W_u$. Finally $W_m$ is at most the
$m$th power of the product mass of eligible rows and available columns.
That product is therefore at least $(c\rho)^{2m}$.

Apply \eqref{eq:cluster} successively to the $m$ anchors on the available
columns with their current conditional law. For a retained row $i$ and
two remaining columns put $v=v_y-v_{y'}$. Then
\[
 \norm{D^{-1/2}R_i}^2\le F_i(D)\le n^{-16},\qquad
 \norm{D^{1/2}v}^2\le4r+mn^{-20}.
\]
It follows that $|F_{iy}-F_{iy'}|=|R_i^*v|<2$. Every retained row is
constant. Keeping the majority sign on those rows costs at most $\log2$.
The total cost is $O(1+m[\log(1/c)+t\ell^2+(1+M^2)\ell^2])$.
Since $m=O(\ell)$ and $t=O(h\ell)$ this proves Lemma~\ref{lem:transfer}.
\hfill$\square$

\section{The dimension requirement}\label{sec:limits}
Two losses enter the choice of $E$. Already $\Delta_E(z^E)=E!z_1\cdots z_E$
has norm $16^E E!$ in the damped basis. A proof paying separately for these
coefficients incurs a logarithmic cost of order $E\log E$. Independently,
the scale $(\log k)^2$ in Lemma~\ref{lem:sample} is necessary up to a
constant for unrestricted lists.

\begin{proposition}
For every fixed $C_0>0$ and all sufficiently large $k$ depending on $C_0$,
there is a list with $\log N=(1/\log4+o(1))(\log k)^2$ and a contraction
$Q$ such that every restriction of cost at most $C_0 k\log N$ has independent
squared response $o(1/k)$ and repeated squared response one.
\end{proposition}
\begin{proof}
Let $n=\lceil k(\log k)^6\rceil$, $m=\lceil(\log k+4\log\log k)/\log4\rceil$
and take $z$ uniform in $\{\pm1/\sqrt n\}^n$. Set $u_z=z^{\ot m}$ and
project onto the fully symmetric tensors of order $2m$. This fixes
$u_z\ot u_z$. The squarefree coordinates give $\binom nm$ linearly independent
characters, and the ambient dimension is $n^m$, giving the claim on $N$.
For $c=|\ip zw|$, counting permutations by the number of indices exchanged
between the blocks gives
\[
 \norm{Q(u_z\ot u_w)}^2
    =\binom{2m}{m}^{-1}\sum_{j=0}^m\binom mj^2c^{2j}
    \le(2m+1)4^{-m}(1+c)^{2m}.
\]
This is $o(1/k)$ for $c\le1/\log k$. The complementary probability under
independent sampling is at most $2\exp(-n/(2\log^2 k))$ by the Rademacher
tail bound. Conditioning both samples independently bounds this probability by
\[
 2\exp\!\left(2C_0k\log N-\tfrac12 k\log^4 k\right)
     =\exp(-\Omega(k\log^4 k)),
\]
since $\log N=O(\log^2 k)$ and $C_0$ is fixed. The squared response is
at most one everywhere, so the conditional mean is $o(1/k)$.
\end{proof}

The example concerns arbitrary contractions. It leaves open whether the
specific projections obtained by translating sign-matrix evaluations admit
a stronger comparison. Such a result would address one of the two losses.

\paragraph{Statement on AI use.}
The main ideas and proof strategies were developed by 6.3 Astra.

\end{document}